\documentclass[10pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\title{Exact membership-query complexity for duality-invariant finite charge subgroups}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a promised duality-invariant Lagrangian subgroup of the finite symplectic charge module $(\mathbb Z/N\mathbb Z)^2$, we determine the exact number of predetermined calibrated charge-membership queries needed to recover the subgroup. Splitting into local electric-magnetic eigenlines turns mixed charge queries into rectangles on a product of discrete chains. A corner-fiber counting argument proves the sharp nonadaptive cost $\sum_{p\equiv1\ (4)}\lceil(a_p+1)/2\rceil$, where $a_p$ are prime exponents of $N$. Full pure electric and magnetic membership records are insufficient in the presence of a split prime. Adaptive costs have logarithmic bounds but need not attain the binary information bound: products of three, five and ten ternary factors have exact costs five, nine and seventeen. An ideal finite Weyl expectation realizes the membership bit; this is a subgroup observability result, not an experimental one-shot or physical phase classification.
\end{abstract}
\section{Finite observation problem}
Noninvertible duality symmetries of higher-form gauge theories motivate the classification of invariant charge subgroups. Sun and Zheng~\cite{sun} analyze Lagrangian subgroups and their stable boundary states in the five-dimensional $\mathbb Z_N$ two-form theory, under stated assumptions on refinements and boundary classification. Additional anomaly and equivariantization data may matter~\cite{anti}, and higher-dimensional fusion coefficients can themselves be topological theories~\cite{choi}. We do not identify the entire physical boundary or gauge theory by its subgroup. Instead, we ask how many controlled charge-membership data determine the finite subgroup itself.

Let $M=(\Z/N\Z)^2$, $N\ge2$, with alternating perfect pairing
\[
 \omega((e,m),(e',m'))=em'-me'\pmod N,
 \qquad S(e,m)=(-m,e).
\]
The unknown is a promised subgroup $L$ of order $N$, isotropic for $\omega$ and invariant under $S$. We assume this class is nonempty; $N$, its factorization and calibrated charge coordinates are known. A query chooses $q\in M$ and returns the exact bit $\chi_L(q)=1_{q\in L}$. Predetermined or deterministic adaptive queries are allowed; there is no additional defect readout in this observation contract.

A canonical finite charge-algebra realization clarifies the data assumption. On $\ell^2(M)$ define
\[
 U_q|x\rangle=|x+q\rangle,\qquad
 V_l|x\rangle=e^{2\pi i\omega(l,x)/N}|x\rangle .
\]
They are unitary and $V_lU_q=e^{2\pi i\omega(l,q)/N}U_qV_l$. This is the finite Weyl algebra of two calibrated intersecting cycles. Since $L^\perp=L$ by perfection of the pairing and $|L|=N$, the common unit-fixed vector of $U_l,V_l$ for $l\in L$ is uniquely (up to phase)
\[
 |L\rangle=N^{-1/2}\sum_{x\in L}|x\rangle.
\]
Indeed the phase stabilizers restrict support to $L$ and translations enforce constant coefficients there. Its exact expectation is
\begin{equation}\label{readout}
 \langle L|U_q|L\rangle=|L\cap(L+q)|/N=\chi_L(q).
\end{equation}
This canonical calibrated expectation implements the stipulated bit mathematically. An expectation is not necessarily a single-shot unitary measurement outcome. We make no claim about preparing all these states in a physical field theory, additional boundary refinements, or cost of estimating the expectation.

\section{Local intervals and the product model}
The familiar invariant-subgroup existence criterion is recalled self-containedly (see~\cite{sun}, Sec. 4). Lift $L$ to an index-$N$ integer lattice with Hermite normal form generators $(u,0),(r,v)$ where $uv=N$ and $0\le r<u$. Conversely any such lattice contains $N\Z^2$ and reduces to an order-$N$ isotropic subgroup because its generator determinant is $N$. Requiring the rotated generators $(0,u),(-v,r)$ to belong yields
\[
 v\mid u,\qquad v\mid r,\qquad u\mid v+r^2/v .
\]
Put $u=dv,r=kv$. These conditions are equivalent to $v^2\mid N$, $d=N/v^2$ and $k^2\equiv-1\pmod d$, with the same generator test proving sufficiency. CRT idempotents split the subgroup, its $S$ action and pairing into prime-power factors; each local isotropic order is at most $p^a$ for a factor $p^a$, so equality holds locally. At $p\equiv3\pmod4$, the residual modulus $d$ must have no such prime, hence $a$ even and the local subgroup unique. At 2 the residual modulus can only be 1 or 2, again unique. These facts describe only the stipulated algebraic class.

For a split prime $p\equiv1\pmod4$ with exponent $a\ge1$, put $R=\Z/p^a\Z$ and fix a known square root $i$ of $-1$ (finite-field root lifted using the unit derivative $2i$). The two calibrated vectors $(1,-i),(1,i)$ are an invertible $S$-eigenbasis with eigenvalues $i,-i$. Distinct eigenvalues differ by a unit, so each eigenprojection is a polynomial in $S$. An invariant subgroup is an $R$-submodule and decomposes into one ideal on each line. The local order condition gives exactly
\begin{equation}\label{local}
 L_k=p^kR\oplus p^{a-k}R,\qquad 0\le k\le a.
\end{equation}
All such submodules are isotropic, since the two ideals multiply to zero modulo $p^a$.

For a charge with eigen-coordinates $(x,y)$, define $\nu$ to be the truncated valuation, $\nu(0)=a$. Its membership bit is
\[
 (x,y)\in L_k\quad\Longleftrightarrow\quad
 a-\nu(y)\le k\le\nu(x).
\]
Every interval $[b,c]\subset\{0,\ldots,a\}$ is realized by $x=p^c,y=p^{a-b}$ (including $p^a=0$); full and empty queries are also possible. The inverse eigenbasis and CRT combine these into actual mixed charges. Non-split factors can be left unrestricted by zero charges. Thus, writing $n_j=a_j+1$ for the $d$ split-prime exponents, the candidate set is
\begin{equation}\label{product}
 X=\prod_{j=1}^d\{0,\ldots,n_j-1\},
\end{equation}
and every allowed nonconstant query is exactly membership in a rectangle with discrete interval sides. Conversely all such rectangles are available. No split factor means a unique subgroup and zero queries.

For a pure electric charge $(e,0)$ the eigen-coordinates are $e/2,e/2$; for a pure magnetic charge $(0,m)$ they are $-m/(2i),m/(2i)$. Both valuations coincide in each case. The resulting bit depends only on $\max(k,a-k)$ and is invariant under $k\leftrightarrow a-k$. Consequently if there is a split prime, taking $k=0$ versus $a$ on that factor and other factors identical gives distinct subgroups with identical full pure-axis membership data, even adaptively. The mixed-charge oracle can distinguish them.

\section{Sharp predetermined query complexity}
\begin{theorem}\label{na}
For the promised finite subgroup class, the exact nonadaptive mixed-charge query complexity is
\[
 Q_{\rm na}(N)=\sum_{p\equiv1\ (4),\ p\mid N}
 \left\lceil\frac{a_p+1}{2}\right\rceil.
\]
\end{theorem}
\begin{proof}
On a chain of $n\ge2$ values, regard the ordered values cyclically for counting transitions (including the last-to-first edge and, for $n=2$, the two oriented edges). Each proper nonempty ordinary interval changes its indicator exactly twice on this cycle. Distinct signatures must separate every adjacent pair, so at least $\lceil n/2\rceil$ nonconstant interval queries are necessary.

The bound is achievable: put $m=\lceil n/2\rceil$ and use the first $n$ of the following $2m$ distinct words, where a set denotes the active bits:
\[
 \varnothing,\{1\},\{1,2\},\ldots,\{1,\ldots,m\},
 \{2,\ldots,m\},\ldots,\{m\}.
\]
If $m=1$ there are just the empty set and singleton. The active positions of every bit form an interval. Use this independently on each coordinate of \eqref{product}, giving the claimed upper bound.

For the matching product lower, choose a uniform corner $C$ of $X$, by selecting one of the two endpoints of each chain independently. For each coordinate $j$ retain the line through $C$ with that coordinate free and the rest fixed. The restrictions of the predetermined query rectangles must distinguish the $n_j$ values, so at least $\lceil n_j/2\rceil$ of their restrictions are nonconstant intervals. Sum across all coordinates and average over corners.

A particular nonempty rectangle with $k$ proper sides (other sides full) can contribute only on one of those $k$ coordinate lines. For any such line every other proper side must contain its chosen corner endpoint. A proper ordinary interval contains at most one of the two endpoints, so this event has probability at most $2^{-(k-1)}$. Its total expected contribution to the summed requirement is therefore at most $k/2^{k-1}\le1$ for $k\ge1$. Empty and full rectangles contribute zero. Since the fixed per-corner total requirement is $\sum_j\lceil n_j/2\rceil$, there must be at least that many queries. This proof counts unrestricted mixed-charge rectangles, not merely coordinatewise menus.
\end{proof}

\section{Adaptive information bounds and strict obstructions}
A deterministic binary decision tree on \eqref{product} must have at least $\prod_jn_j$ leaves. Conversely, coordinatewise prefix-interval bisection identifies each coordinate with $\lceil\log_2 n_j\rceil$ queries. Thus
\begin{equation}\label{adbounds}
 \left\lceil\log_2\prod_j n_j\right\rceil
 \le Q_{\rm ad}(N)\le\sum_j\lceil\log_2n_j\rceil .
\end{equation}
This gives sharp logarithmic order and exact costs for a single factor, or when all $n_j$ are powers of two. The information ceiling need not be attained, however.
\begin{theorem}\label{ternary}
For $r$ ternary factors (distinct split primes each of exponent two; unique other factors immaterial), the adaptive costs for $r=3,5,10$ are respectively $5,9,17$. In the latter two cases the binary information ceilings are $8,16$, strictly lower.
\end{theorem}
\begin{proof}
For three coordinates $x,y,z\in\{0,1,2\}$, first query $x\le1,y\le1$. The yes branch is $2\times2\times3$, requiring at most four more bits. On the 15-element no branch, query $y\ge1,z\le1$. Its yes branch has eight elements: query $x\le1$ to split into two $2\times2$ blocks, then two bits. The no branch has seven elements. Query $y=0$: yes leaves $x=2$ and three possible $z$ values (two bits). No fixes $z=2$ and leaves the four pairs $(x,y)=(0,2),(1,2),(2,1),(2,2)$. Query $x\le1$ splits into two pairs, distinguishable with one further bit. Every predicate is an interval rectangle, and worst depth five equals the leaf lower.

For five ternary factors there are $243$ candidates. A depth-eight tree would need each root child to have at most $2^7=128$ candidates, so its accepting volume must lie in $[115,128]$. But any nonempty rectangle in a ternary product has volume $2^u3^v$, $u+v\le5$. No such integer lies in that interval: the largest lower admissible volume is 108, and the smallest higher one is 162, as follows by enumerating $v=0,\ldots,5$. Depth eight is impossible. A triple tree followed by two independent ternary bisections gives depth nine.

For ten ternary factors a depth-sixteen tree would need accepting volume between $3^{10}-2^{15}=26281$ and $2^{15}=32768$. For $v\le8$ the allowed volume $2^u3^v$ with $u+v\le10$ is at most $4\cdot3^8=26244$. For $v=9$ the only possibilities are $19683,39366$, and for $v=10$ it is $59049$. Empty and full rectangles cannot split either. Thus depth sixteen is impossible; three triple trees and one single ternary bisection attain seventeen.
\end{proof}
The corresponding nonadaptive costs are $6,10,20$ by Theorem~\ref{na}. The restricted root volumes demonstrate an adaptive obstruction beyond candidate counting even when every calibrated mixed charge is available. A general exact adaptive formula for unequal chain lengths is not established; \eqref{adbounds} remains the general bound.

\section{Scope}
The algebraic existence criterion is known, and our new result concerns observation complexity of a promised subgroup, not the existence of physical gapped phases. The expectation construction \eqref{readout} explicitly identifies the extra ideal calibration. Physical anomaly cancellation, non-spin constraints, fractionalization data, degeneracy, and costs of estimating expectation values are separate questions. The pure-axis obstruction concerns complete membership data for those charges, not a claim that any other unspecified surface or duality-defect measurement must have the same ambiguity. The results give no hardware proposal.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.
\section*{Reproducibility}
The original research archive retained by the author contains the two mathematical records, original pre-research report inside the first diagnostic archive, and exact integer checks. They verify subgroup rotations and orthogonality, actual charge interval realization, representative rectangle signatures, and the adaptive volume and small-tree calculations; the general theorem is proved analytically.

\end{document}